\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Canonical rings and derived embeddings}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Canonical Rings and Birationality of Derived Embeddings},
  pdfkeywords={Derived categories, fully faithful functors, canonical rings, birational geometry}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\D}{\mathrm D^b}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\HH}{\mathcal H}
\newcommand{\kk}{\mathbf k}
\newcommand{\cA}{\mathcal A}
\newcommand{\RR}{\mathbf R}
\allowdisplaybreaks[2]
\begin{document}
\title{Canonical Rings and Birationality of Derived Embeddings}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let $F\colon\D(X)\to\D(Y)$ be a fully faithful $\C$-linear exact functor between smooth connected projective complex varieties of the same dimension. We construct graded injections of canonical rings from $X$ to $Y$ and of anticanonical rings from $Y$ to $X$, without positivity assumptions. The key step is to show that every iterate of the Serre comparison is nonzero on a fixed subquotient of a cohomology sheaf of the kernel whose support dominates both factors. We prove this by pairing the comparison with the action of a top-degree class of the source diagonal. If $K_X$ or $-K_Y$ is big, the kernel is generically a shifted line bundle on a graph, and the induced birational map satisfies $X\leq_K Y$. This settles the general-type case over $\C$ of Kawamata's Question~2.6. We also prove that a fully faithful endofunctor is an equivalence if either sign of the canonical divisor is semiample. Finally, we give a bound for the drop in anticanonical degree between Fano varieties and construct a fourfold counterexample to Voet's birational morphism conjecture with $K_X$ ample.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let $X$ and $Y$ be smooth connected projective varieties over $\C$, and write $\D(X)$ for the bounded derived category of coherent sheaves on $X$. Suppose that $\dim X=\dim Y=d$ and that there is a $\C$-linear fully faithful exact functor
\[
                         F\colon\D(X)\longrightarrow\D(Y).
\]
The dimension inequality $\dim X\leq\dim Y$ holds for fully faithful functors between smooth projective varieties by Olander \cite{Ola}. We study the equality case. What can one recover about the birational geometry of $X$ from its image in $\D(Y)$? For an equivalence, compatibility with the Serre functors identifies the canonical rings and their anticanonical counterparts. If one of these rings has maximal growth, Kawamata's theorem gives a birational map and equality of the pulled-back canonical divisors \cite{Kaw02}. For an embedding the ambient Serre functor can move the image. Even if the first comparison of the Serre functors is nonzero, it is necessary to control its iterates to use a pluricanonical system.

\paragraph{Section rings.}
For a line bundle $M$ on $Z$ set $R(Z,M)=\bigoplus_{m\geq 0}H^0(Z,M^m)$, and use divisor notation for the same ring. Our first result compares the complete systems in every degree.

\begin{theorem}\label{thm:rings}
For $F$ as above there are injective graded $\C$-algebra homomorphisms
\begin{equation}\label{eq:rings}
 t_F\colon R(X,K_X)\lhook\joinrel\longrightarrow R(Y,K_Y),
 \qquad
 r_F\colon R(Y,-K_Y)\lhook\joinrel\longrightarrow R(X,-K_X).
\end{equation}
In particular, for all $m\geq 1$,
\[
 h^0(X,mK_X)\leq h^0(Y,mK_Y),\qquad
 h^0(Y,-mK_Y)\leq h^0(X,-mK_X).
\]
The same inequalities hold for Iitaka dimensions and volumes in the respective directions.
\end{theorem}

There are no positivity assumptions in Theorem~\ref{thm:rings}. In degree one the inequality for canonical sections already follows from the split injection on Hochschild homology and the Hochschild--Kostant--Rosenberg identification in extremal degree \cite{KuzHH}. Higher degrees present a different problem even when a canonical section exists, since multiplication of degree-one sections need not generate the canonical ring. The maps in \eqref{eq:rings} also control the supports of point images. For instance, every point of $Y$ at which some transferred pluricanonical section is nonzero has its skyscraper sheaf in the essential image of $F$.

\paragraph{Birationality.}
For a birational map $f\colon X\dashrightarrow Y$, write $X\leq_K Y$ along $f$ if on a smooth common resolution $u\colon W\to X$, $v\colon W\to Y$ of $f$ one has
\[
                              v^*K_Y-u^*K_X\geq 0
\]
using a common rational top form. The condition persists under further resolution.

\begin{theorem}\label{thm:bir}
Suppose that $K_X$ is big or that $-K_Y$ is big. There are dense opens $U\subset X$, $V\subset Y$, an isomorphism $f\colon U\to V$, a line bundle $N$ on $U$ and an integer $a$ such that the Fourier--Mukai kernel $P$ of $F$ satisfies
\[
                  P|_{U\times Y}\simeq (\id_U,f)_*N[a].
\]
The induced birational map satisfies $X\leq_KY$ and $\rho(X)\leq\rho(Y)$, where $\rho$ denotes the Picard number.
\end{theorem}

Kawamata \cite[Question~2.6]{KawSurvey} asks whether an equal-dimensional derived embedding implies $X\leq_KY$ when $K_X$ or $-K_X$ is big. Theorem~\ref{thm:bir} answers the general-type case. Its second hypothesis concerns the \emph{target}. The case in which only $-K_X$ is big remains outside the theorem. Without positivity hypotheses the reverse implication, from a $K$-inequality to the existence of an embedding, fails in every dimension at least three by Zhang and Zhang \cite{ZZ}.

In the fully faithful setting, the question in \cite[Question~5.1.2]{Voet} is whether a functor from a variety of general type is birationally fully faithful in equal dimension. Theorem~\ref{thm:bir} gives this property after a shift. Voet already proved that a birationally fully faithful functor gives effectivity up to linear equivalence on a common resolution \cite[Theorem~4.2.3]{Voet}. Calabrese \cite[Corollary~1.2]{Cal} and Li, Lin and Zhao \cite[Theorem~1.1]{LLZ} establish birationality once a skyscraper goes to a skyscraper. In particular, \cite[Corollary~1.3]{LLZ} proves birationality when $K_X$ is ample and $H^0(X,K_X)\ne0$. Our contribution to this argument is to produce the point from an arbitrary birational pluricanonical system. Neither ampleness nor a nonzero canonical form is required. In particular the argument applies when $X$ is of general type and $p_g(X)=0$. For a big anticanonical divisor on $Y$, the same method controls the support of a point image directly.

The distinction between a birational map and a birational morphism persists for ample $K_X$. In Section~\ref{sec:example} we construct smooth projective fourfolds with an embedding $\D(X)\hookrightarrow\D(Y)$ and $K_X$ ample for which there is no birational morphism $Y\to X$. This gives a counterexample to \cite[Conjecture~5.1.5]{Voet}.

\paragraph{Essential surjectivity.}
An embedding need not be an equivalence even if it induces an isomorphism on canonical rings, as pullback by a blow-up shows. Equality in one degree suffices when the corresponding complete linear system is basepoint-free.

\begin{theorem}\label{thm:rigidity}
The functor $F$ is an equivalence if for some $m>0$ either of the following conditions holds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item $\omega_Y^m$ is globally generated and $h^0(X,mK_X)=h^0(Y,mK_Y)$.
\item $\omega_X^{-m}$ is globally generated and $h^0(X,-mK_X)=h^0(Y,-mK_Y)$.
\end{enumerate}
Consequently, if $K_X$ or $-K_X$ is semiample, every nonzero full exact $\C$-linear endofunctor of $\D(X)$ is an autoequivalence.
\end{theorem}

For $m=1$ in (i), global generation of $\omega_Y$ alone suffices by \cite[Corollary~1.5]{KO}. For $m>1$ the proof uses the subspace of sections transferred from $X$.

The endofunctor assertion proves the indicated cases of the endofunctor conjecture of Canonaco and Stellari \cite[Conjecture~6.1]{CS}, also discussed by Kuznetsov \cite[Remark~2.14]{KuzCY}. The passage from nonzero full to fully faithful is due to Canonaco, Orlov and Stellari \cite{COS}. For Fano varieties of equal dimension we obtain a numerical obstruction to proper embeddings in Corollary~\ref{cor:fano}. In particular equality of Picard numbers forces a geometric equivalence.

\paragraph{The argument.}
Write $p,q$ for the projections from $X\times Y$. The adjunctions give a morphism
\[
               b\colon P\longrightarrow P\otimes J,\qquad
               J=p^*\omega_X^{-1}\otimes q^*\omega_Y .
\]
Voet already proposed comparing the adjoint kernels in the discussion following \cite[Question~5.1.2]{Voet}. Taking a determinant directly can give zero if the comparison has deficient rank. We instead use a trace to find a single coherent subquotient of a cohomology sheaf of $P$ on which the induced map is generically nonnilpotent and whose support dominates both varieties. The Serre dual of the identity of $\OO_{\Delta_X}$ acts by convolution in degree $2d$. Pairing this action with $b$ gives a nonzero scalar. Additivity of the trace permits passage to coherent sheaves. A nilpotent map contributes zero, and the degree $2d$ forces vanishing for sheaves pushed forward from a target of dimension less than $d$. This proves the required nonnilpotence in Section~\ref{sec:trace}. Section~\ref{sec:transfer} constructs the two homomorphisms and Section~\ref{sec:points} recovers the birational map by comparing ratios of sections. Section~\ref{sec:rigidity} proves the equivalence criteria.

\section{A trace on the product}\label{sec:trace}
\subsection{Kernels and the Serre comparison}

All functors below are exact and $\C$-linear. We identify $\D(Z)$ with $\Perf(Z)$ for smooth $Z$ and use derived operations unless an ordinary sheaf operation is specified. We suppress the distinction between a Fourier--Mukai functor and its kernel in formulas for convolution. Thus $BA$ means first $A$, then $B$. Denote the identity kernel by $D_Z=\Delta_{Z*}\OO_Z$ and the kernel of tensor product by $\omega_Z$ by $T_Z=\Delta_{Z*}\omega_Z$. In particular $T_Z^j=\Delta_{Z*}\omega_Z^j$ for all integers $j$.

By Orlov representability \cite{OrRep,Huy}, $F$ is a Fourier--Mukai functor with a perfect kernel $P$ on $B=X\times Y$. Its left and right adjoints $L$ and $R$ have kernels, written before interchanging the factors,
\[
                    P^\vee\otimes q^*\omega_Y[d],
               \qquad P^\vee\otimes p^*\omega_X[d],
\]
respectively. We use the unit and counit maps under convolution, as in \cite[Chapter~5]{Huy} and \cite{AL}. More explicitly, for each smooth projective $Z$, postcomposition by $L,F,R$ gives a triple of adjoint functors on kernels with source $Z$. The adjunctions follow by duality for the projections from $Z\times X\times Y$ and the projection formula. They commute with precomposition of kernels by associativity and base change. Evaluating their units and counits on identity kernels gives the maps used below, with the triangle identities in the kernel categories. The maps $D_X\to RF$ and $LF\to D_X$ are isomorphisms of kernels. Indeed, the transform of either cone vanishes on all skyscrapers of $X$, so its derived restrictions to all source fibers are zero. Derived Nakayama then gives the assertion. In particular
\begin{equation}\label{eq:post}
  \Perf(Z\times X)\longrightarrow\Perf(Z\times Y),\qquad M\longmapsto FM
\end{equation}
is fully faithful for every smooth projective $Z$, by applying the same unit to $M$.

The two adjoint formulas give an isomorphism $\sigma\colon T_X L\xrightarrow{\sim} RT_Y$. Here equality of dimensions cancels the Serre shifts. Write $\eta\colon D_Y\to FL$ for the unit of $L\dashv F$, $\epsilon\colon FR\to D_Y$ for the counit of $F\dashv R$, and $\ell\colon LF\xrightarrow{\sim} D_X$ for the other counit. Define
\begin{align}
 \theta\colon FT_XL &\xrightarrow{F\sigma} FRT_Y
                         \xrightarrow{\epsilon T_Y} T_Y,\label{eq:theta}\\
 \alpha\colon FT_X &\xrightarrow{FT_X\ell^{-1}}FT_XLF
                         \xrightarrow{\theta F}T_YF.\label{eq:alpha}
\end{align}
The adjoint of $\alpha$ under $F\dashv R$ is the isomorphism
$T_X\xrightarrow{T_X\ell^{-1}} T_XLF\xrightarrow{\sigma F}RT_YF$.
In particular $\alpha\ne 0$. Tensoring its kernel map by $p^*\omega_X^{-1}$ gives $b\colon P\to P\otimes J$ as in the introduction. Set $\alpha_0=\id_F$ and
\begin{equation}\label{eq:iter}
 \alpha_m=(T_Y^{m-1}\alpha)\circ(\alpha_{m-1}T_X)
      \colon FT_X^m\longrightarrow T_Y^mF .
\end{equation}
After canceling $p^*\omega_X^m$ this is the twisted iterate
$b^{(m)}\colon P\to P\otimes J^m$, obtained by composing $b$ with its successive twists. An isomorphism for the adjoint of $\alpha$ alone gives no corresponding assertion for the adjoint of $\alpha_m$.

\begin{theorem}\label{thm:detect}
There exist an integer $i$, an integral closed subvariety $W\subset B$ dominating both $X$ and $Y$, and a nonzero torsion-free coherent sheaf $N$ on $W$ with the following properties. Its pushforward to $B$ is a subquotient of $\HH^i(P)$ by subsheaves preserved, up to twist, by $\HH^i(b)$. The induced map
\[
                              N\longrightarrow N\otimes J|_W
\]
is nonnilpotent at the generic point of $W$, after any trivialization of $J$ there. In particular, for every $m>0$ and all nonempty opens $U\subset X$, $V\subset Y$,
\begin{equation}\label{eq:nonvan}
                      \HH^i(b^{(m)})|_{U\times V}\ne0 .
\end{equation}
\end{theorem}

For $d=0$ both varieties are points, and full faithfulness sends the one-dimensional vector space to a shift of itself. All assertions follow at once. We assume $d>0$ in what follows.

\subsection{The class of the source diagonal}

On $X\times X$ choose a nonzero morphism
\[
                \xi\colon D_X\longrightarrow D_X\otimes p_1^*\omega_X^2[2d],
\]
where $p_1$ is the first projection. The target is the Serre transform of $D_X$, since $\omega_{X\times X}|_{\Delta_X}=\omega_X^2$. The space of these morphisms is one-dimensional, dual to $\End(D_X)=\C$. For any smooth projective $Z$ and $M\in\Perf(X\times Z)$, convolution with $\xi$ gives a morphism
\[
 a_M=M\xi\colon M\longrightarrow M\otimes\operatorname{pr}_X^*\omega_X^2[2d].
\]
This formula uses the projection formula on the source diagonal. In particular $a_M$ is natural in the kernel $M$.

On $B$ put $A=p^*\omega_X^2$, so $A\otimes J=\omega_B$. For any $M\in\Perf(B)$ equipped with $c\colon M\to M\otimes J$, define
\begin{equation}\label{eq:lambda}
        \lambda(M,c)=\Tr_B\big((c\otimes A[2d])\circ a_M\big)\in\C,
\end{equation}
where $\Tr_B$ denotes the Serre trace. For a perfect complex this trace is the composite of the evaluation trace with coefficients in $\omega_B[2d]$ and the duality map $H^{2d}(B,\omega_B)\to\C$.

\begin{lemma}\label{lem:pair}
One has $\lambda(P,b)\ne0$ and $\dim_\C\Hom_B(P,P\otimes J)=1$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:post} with $Z=X$ to $\xi$. It identifies $a_P$ with a generator of
\[
 \Hom_B(P,P\otimes A[2d])
 \simeq\Hom_{X\times X}(D_X,D_X\otimes p_1^*\omega_X^2[2d]) .
\]
Serre duality on $B$ identifies the dual of this line with
\[
 \Hom_B(P\otimes A[2d],P\otimes\omega_B[2d])
                     \simeq \Hom_B(P,P\otimes J).
\]
The nonzero morphism $b$ spans the latter space. The pairing of these two generators is \eqref{eq:lambda}.
\end{proof}

\subsection{Additivity and the two projections}

We include the compatibility needed to pass from the perfect kernel to coherent subquotients. Use the stable $\infty$-category of perfect complexes and form the category of pairs $(M,c)$ as the pullback
\[
 \Perf(B)^{[1]}\mathop{\times}_{\Perf(B)\times\Perf(B)}\Perf(B),
\]
where the maps are evaluation at the two endpoints and $M\mapsto(M,M\otimes J)$. A morphism of pairs thus includes a homotopy making the square commute. Here the pullback is taken in $\infty$-categories. Both functors to the base are exact, so this category is stable and cofibers are computed on the underlying arrows. We choose representatives of the maps $c$ and $\xi$ in the enhancement. Their traces depend only on the homotopy classes. The standard truncation functors on bounded coherent complexes commute with tensoring by $J$. Since $B$ is smooth, truncation therefore supplies cofiber sequences of pairs in this category.

\begin{lemma}\label{lem:add}
The function $\lambda$ is additive on cofiber sequences of pairs. If the map induced by $c$ on each cohomology sheaf is twisted-nilpotent, then $\lambda(M,c)=0$.
\end{lemma}
\begin{proof}
Set $H=\omega_B[2d]$. In the stable category of complexes, convolution is exact separately in each kernel variable. Fixing the arrow $\xi$ gives the natural transformation $a$ between the identity functor and tensor product by $A[2d]$. Composing it with the tautological arrow of a pair, twisted by $A[2d]$, gives the exact functor
\[
       (M,c)\longmapsto
       \big[M\xrightarrow{a_M}M\otimes A[2d]
                      \xrightarrow{c\otimes A[2d]}M\otimes H\big]
\]
to the arrow category, where the displayed arrows are composed. Indeed, their source and target functors are exact and cofibers of arrows are pointwise. Thus for any cofiber sequence of pairs, the three composites form a cofiber sequence in the arrow category, with source sequence $M_1\to M_2\to M_3$ and target sequence its tensor product with $H$. In particular the target sequence, including its nullhomotopy, is obtained by tensoring the source sequence with $H$. The third vertical map is the induced map on cofibers. This compatibility is essential for applying trace additivity.

Apply additivity of generalized traces \cite[Theorem~5.27]{CCRY} in the presentably symmetric monoidal stable category of quasi-coherent complexes on $B$. The $M_j$ are dualizable, and the input and output coefficients are $\OO_B$ and $H$. With these coefficients the generalized trace is precisely the composite
\[
 \OO_B \xrightarrow{\mathrm{coev}} M_j^\vee\otimes M_j
 \xrightarrow{\id\otimes f_j} M_j^\vee\otimes M_j\otimes H
 \xrightarrow{\mathrm{ev}\otimes\id} H,
\]
where $f_j=(c_j\otimes A[2d])\circ a_{M_j}$ and coevaluation includes the symmetry. Thus $\Tr(f_2)=\Tr(f_1)+\Tr(f_3)$ in $\Hom_B(\OO_B,H)$. Applying the duality map gives the claimed formula for $\lambda$.

For a coherent sheaf $S$ with $c^{(n)}=0$, filter $S$ by $S_j=\ker(c^{(j)})$ for $0\leq j\leq n$, with $c^{(0)}=\id_S$. Then $c(S_j)\subset S_{j-1}\otimes J$ for $j>0$. The successive quotients have zero map. The short exact sequences and their twisted maps are diagrams of sheaves and give cofiber sequences of pairs. Additivity gives $\lambda(S,c)=0$. In general, apply the truncation sequences and use $\lambda(M[1],c[1])=-\lambda(M,c)$, which follows from the cofiber of $(M,c)\to 0$.
\end{proof}

\begin{lemma}\label{lem:vanish}
If at least one of the projections of $\Supp M$ is not surjective, then $\lambda(M,c)=0$ for every $c$.
\end{lemma}
\begin{proof}
Suppose first that the projection to $X$ is not surjective. For any closed $x\in X$, the quotient $D_X\to\kk(x,x)$ is nonzero. By Serre duality there is a map from $\kk(x,x)$ to the Serre transform of $D_X$ whose composite with this quotient has nonzero trace. Rescaling realizes $\xi$ as that composite. Choose $x$ outside $p(\Supp M)$. Then convolution of $M$ with $\kk(x,x)$ is zero, since it uses the zero derived restriction of $M$ over $x$. Hence $a_M=0$.

For the other projection, first take a smooth projective $Z$ of dimension $e<d$, a morphism $h\colon Z\to Y$ and a coherent sheaf $S'$ on $X\times Z$. Let $M=\RR(\id_X\times h)_* S'$. Associativity of convolution with the graph kernel of $h$ gives
\[
                a_M=\RR(\id_X\times h)_*(a_{S'}).
\]
Here $a_{S'}$ lies in $\Ext^{2d}_{X\times Z}(S',S'\otimes\operatorname{pr}_X^*\omega_X^2)$. Its dual by Serre duality is an Ext group of degree $e-d<0$ between coherent sheaves. Thus $a_M=0$. This also holds for a finite disjoint union of such $Z$.

We now assume $\Supp M\subset X\times E$ for a proper reduced closed subset $E\subset Y$, and argue by induction on $\dim E$. The case $E=\varnothing$ is immediate. By Lemma~\ref{lem:add} and truncation it suffices to treat a sheaf. Some power of the ideal of $X\times E$ annihilates this sheaf. The filtration by powers of the ideal is preserved up to twist, so we may treat a coherent sheaf $S$ on $X\times E$ pushed forward to $B$.

Let $h_0\colon Z\to E$ be the disjoint union of projective resolutions of its irreducible components. It is an isomorphism over an open $E^\circ$ dense in every component. Set $g=\id_X\times h_0$ and take $S'=g^*S$ by \emph{ordinary} pullback. There is a natural map
\begin{equation}\label{eq:devis}
                   S\longrightarrow g_*g^*S\longrightarrow\RR g_*S'.
\end{equation}
The first map is ordinary adjunction. The second is the inclusion of the degree-zero truncation, since the higher direct images have nonnegative degrees. Equip $S'$ with the ordinary pullback of the twisted map on $S$, and use the projection formula to equip $\RR g_*S'$ with its twisted map. The adjunction square commutes already on sheaves. For the second arrow, functoriality of truncation and $t$-exactness of a line bundle twist give a commuting square in the enhancement. Thus the composite defines a morphism of pairs without any perfectness assumption on $X\times E$. After pushforward to $B$ all terms are bounded coherent and hence perfect. The last term has zero $a$ by the previous paragraph applied to $Z\to E\hookrightarrow Y$. The cone of the composite is supported over $E\setminus E^\circ$, which has smaller dimension. Its trace is zero by induction, so additivity gives the same conclusion for $S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:detect}]
By Lemmas~\ref{lem:pair} and \ref{lem:add}, some cohomology sheaf of $P$ with its induced map has nonzero trace. Filter it by invariant subsheaves so the factors are torsion-free on integral subvarieties. Explicitly, for a nonzero sheaf $S$ choose an irreducible component $W$ of maximal dimension in its support. Take the quotient of its ordinary restriction to $W_{\rm red}$ by torsion. This quotient has positive rank by Nakayama at the generic point. Both restriction and removal of torsion respect the twisted map. Replacing $S$ by the kernel decreases the sum of the generic lengths in that dimension, so induction on dimension and that sum gives a finite filtration.

At least one factor $N$ has nonzero trace. Here and below the trace on a factor is computed after its closed pushforward to $B$. Its support $W$ dominates both varieties by Lemma~\ref{lem:vanish}. If the induced map were nilpotent over $\C(W)$, some iterate would have torsion image in a torsion-free sheaf, and would vanish everywhere. This would contradict Lemma~\ref{lem:add}. Since $W$ is integral, every $U\times V$ in the statement meets it in a dense open subset of $W$. The iterate on $N$ is induced by $\HH^i(b^{(m)})$, proving \eqref{eq:nonvan}.
\end{proof}

\begin{corollary}\label{cor:corr}
There are a smooth connected projective $d$-fold $Z$ and generically finite surjections $u\colon Z\to X$, $v\colon Z\to Y$ such that
\[
                         v^*K_Y-u^*K_X\sim_{\mathbb Q} E
\]
for an effective rational divisor $E$ on $Z$. In particular, if $K_X$ is pseudo-effective then so is $K_Y$.
\end{corollary}
\begin{proof}
On a smooth projective resolution $\widetilde W\to W$ take the ordinary pullback of $N$ modulo torsion. Write $J'$ for the pullback of $J$. On its locally free locus the coefficient of $t^j$ in $\det(1+t c)$, computed in a local frame of $J'$ for the induced map $c$, defines a section of $(J')^j$ by homogeneity. These sections extend over $\widetilde W$ by normality, as the excluded locus has codimension at least two. Some coefficient of positive degree $j$ is nonzero by Theorem~\ref{thm:detect}.

If $\dim W>d$, take a general complete intersection $Z$ of $\dim W-d$ very ample divisors on $\widetilde W$. Bertini gives a smooth integral variety, and we can choose $Z$ to meet the nonvanishing locus of the section. Both projections remain dominant since the top intersection of the very ample class on each generic fiber is positive. Otherwise set $Z=\widetilde W$. The divisor of the restricted coefficient divided by $j$ gives $E$. Pseudo-effectivity pulls back under $u$, and pushing forward by $v$ gives the last assertion by the projection formula.
\end{proof}

\section{Transfer of sections}\label{sec:transfer}

For a smooth projective variety $Z$ and any integer $j$ there is an identification
\[
       \Hom_{Z\times Z}(D_Z,T_Z^j)=H^0(Z,\omega_Z^j).
\]
Indeed the two kernels are sheaves on the diagonal and the Hom has degree zero. We regard sections as morphisms of kernels via this identification. In formulas such as $(p^*s)b^{(m)}$ we multiply by a section on the target of the twisted map, with the corresponding line factors understood.

\begin{proposition}\label{prop:maps}
For every $m>0$ there are linear maps
\[
 \begin{split}
 t_m&\colon H^0(X,\omega_X^m)\longrightarrow H^0(Y,\omega_Y^m),\\
 r_m&\colon H^0(Y,\omega_Y^{-m})\longrightarrow H^0(X,\omega_X^{-m})
 \end{split}
\]
characterized by the identities of kernel morphisms
\begin{align}
 (p^*s)b^{(m)}&=(q^*t_m(s))\id_P
       &&\text{in }\Hom_B(P,P\otimes q^*\omega_Y^m),\label{eq:pos}\\
 (q^*u)b^{(m)}&=(p^*r_m(u))\id_P
       &&\text{in }\Hom_B(P,P\otimes p^*\omega_X^{-m}).\label{eq:neg}
\end{align}
\end{proposition}
\begin{proof}
For the second identity apply \eqref{eq:post} to the pair $D_X,T_X^{-m}$. It identifies the Hom space on the right of \eqref{eq:neg} with $H^0(X,\omega_X^{-m})$ by multiplication with pullbacks from $X$. This gives existence and uniqueness of $r_m$.

For the first identity we need a morphism on the target diagonal. Given $s\colon D_X\to T_X^m$, define $t_m(s)$ by the composite
\begin{equation}\label{eq:construct}
 \begin{split}
 D_Y &\xrightarrow{\eta} FL
     \xrightarrow{FsL} FT_X^mL
     \xrightarrow{\alpha_{m-1}T_XL} T_Y^{m-1}FT_XL
     \xrightarrow{T_Y^{m-1}\theta} T_Y^m .
 \end{split}
\end{equation}
The last map uses the right counit in \eqref{eq:theta}. To compute its restriction, compose \eqref{eq:construct} on the right with $F$. The triangle identity gives $\eta F=F\ell^{-1}$. Moving $\ell^{-1}$ through $s$ and $\alpha_{m-1}$ by the interchange law for convolution gives
\[
 \begin{aligned}
 t_m(s)F
  &=T_Y^{m-1}\big((\theta F)\circ(FT_X\ell^{-1})\big)
                             \circ(\alpha_{m-1}T_X)\circ F s\\
  &=\alpha_m\circ F s .
 \end{aligned}
\]
In terms of $P$ this is precisely \eqref{eq:pos}. Both operations are linear in the starting section.

Finally, multiplication by a section on $Y$ is detected on $P$. In fact $q(\Supp P)=Y$ by Theorem~\ref{thm:detect} and properness. At any point of $\Supp P$ the derived residue-field fiber of $P$ is nonzero. A section nonvanishing at its projection acts invertibly there. This proves uniqueness in \eqref{eq:pos}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rings}]
Let $s$ be a nonzero section on the source. If $t_m(s)=0$, then \eqref{eq:pos} makes $b^{(m)}$ vanish over $\{s\ne0\}\times Y$, contradicting \eqref{eq:nonvan}. For a nonzero section $u$ on the target the same argument with $X\times\{u\ne0\}$ and \eqref{eq:neg} proves $r_m(u)\ne0$.

For $s$ and $s'$ of positive degrees $m$ and $n$, twist the identity \eqref{eq:pos} for $s'$ by $q^*\omega_Y^m$ and compose with the identity for $s$. Commuting line multiplications past the intervening twists gives
\[
   (q^*(t_m(s)t_n(s')))\id_P
          =(p^*(ss'))b^{(m+n)}
          =(q^*t_{m+n}(ss'))\id_P.
\]
Uniqueness gives multiplicativity. The same composition, now twisting \eqref{eq:neg} by $p^*\omega_X^{-m}$, proves multiplicativity of $r$. Set the degree-zero maps equal to the identity of $\C$. The dimensions of the graded pieces give the stated inequalities and the corresponding bounds for volumes. For Iitaka dimensions use the transcendence degrees of the section rings, with value $-\infty$ when all positive pieces vanish.
\end{proof}

\begin{remark}[Normalization and composition]\label{rem:scalar}
Replacing $b$ by $z b$, with $z\in\C^*$, rescales both transfers in degree $m$ by $z^m$. Lemma~\ref{lem:pair} shows that the linear systems and ratios of sections are independent of this choice. For an equivalence one recovers the identifications used in the study of canonical fibrations \cite{Toda}.

The transfers compose up to this normalization. Given another embedding $G\colon\D(Y)\to\D(Z)$ with $\dim Z=d$, take
\[
          \alpha_{GF}=(\alpha_G F)\circ(G\alpha_F).
\]
This comparison is nonzero. Its adjoint under $G\dashv R_G$ is $\alpha_F$ followed by the isomorphism $T_YF\to R_GT_ZGF$. It is therefore a permissible choice by Lemma~\ref{lem:pair}. Interchange of convolution gives
$\alpha_{GF,m}=(\alpha_{G,m}F)\circ(G\alpha_{F,m})$ by induction. The identities
$t_{F,m}(s)F=\alpha_{F,m}\circ Fs$ and $(uF)\circ\alpha_{F,m}=F r_{F,m}(u)$, with negative sections written as maps $T^m\to D$, then give
\[
              t_{GF}=t_G\circ t_F,\qquad r_{GF}=r_F\circ r_G
\]
by uniqueness in Proposition~\ref{prop:maps}.
\end{remark}

\begin{proposition}\label{prop:good}
Let $y\in Y$ be a closed point. If $t_m(s)(y)\ne0$ for some $m>0$ and $s\in H^0(X,\omega_X^m)$, then $\kk(y)$ is in the essential image of $F$. If $\omega_X^m$ is globally generated, the points whose skyscrapers belong to the image are exactly the complement of the base locus of the transferred degree-$m$ system.
\end{proposition}
\begin{proof}
Evaluating \eqref{eq:construct} at $\kk(y)$ gives an isomorphism to its twist that factors through $FL(\kk(y))$ whenever $t_m(s)(y)\ne0$. Thus $\kk(y)$ is a direct summand of an object in the image. The image is closed under summands by full faithfulness and idempotent completeness.

Conversely, suppose $F(C)\simeq\kk(y)$. Then $T_YF(C)$ is in the image as well, so $\epsilon$ is invertible on it. It follows from \eqref{eq:alpha} that $\alpha(C)$ is invertible and $FT_X(C)\simeq\kk(y)$. Repeating this step gives invertibility of $\alpha_m(C)$. Choose $x\in\Supp C$ and $s$ nonvanishing at $x$ by global generation. The morphism $s_C$ is nonzero by derived restriction at $x$. Hence $t_m(s)$ acts nontrivially on $\kk(y)$ by $t_m(s)F=\alpha_m\circ F s$.
\end{proof}

For comparison, Kawatani and Okawa \cite[Theorem~1.2]{KO} show that in any two-term semiorthogonal decomposition of $\D(Y)$, one component is supported on the base locus of $|K_Y|$. In our setting the transferred systems specify the component and allow higher powers. Indeed, if some plurigenus of $X$ is positive, the right orthogonal to $F(\D(X))$ is supported on the common zero set of the transferred positive-degree sections. Each object in that orthogonal has vanishing graded Homs from the corresponding skyscrapers by Proposition~\ref{prop:good}. Serre duality and the derived fiber criterion then give the support assertion.

If $\omega_X^m$ is globally generated, the degree-$m$ base locus in Proposition~\ref{prop:good} admits an intrinsic description. On closed points it equals
\[
  \bigcup_{C\in F(\D(X))^\perp}\Supp C .
\]
Indeed the inclusion from right to left follows above. Conversely, if $y$ is outside this union, then $\Hom(\kk(y),C[j])=0$ for all $C$ in the right orthogonal and all $j$. Admissibility gives $\kk(y)\in{}^\perp(F(\D(X))^\perp)=F(\D(X))$, so Proposition~\ref{prop:good} applies. In particular this base locus is independent of the globally generated power chosen on $X$.

\section{From linear systems to a birational map}\label{sec:points}

The two signs in Theorem~\ref{thm:rings} lead to the same argument with the roles of a point image and a point preimage exchanged. We first record a fact about linear systems. For a finite-dimensional space $V$ of sections write $\phi_V$ for its rational map to $\PP(V^\vee)$, defined off its base locus. We use the convention that projective space parametrizes lines.

\begin{lemma}\label{lem:systems}
Let $j\colon R(Z,M)\hookrightarrow R(Z',M')$ be a graded injection of section rings of integral projective varieties. Put $V=H^0(Z,M^m)\ne0$ and identify $j(V)$ with $V$. Then $\phi_V$ and $\phi_{j(V)}$ have the same image closure. If $\phi_V$ is birational onto this closure, there is a nonempty open of $Z'$ on which every value of $\phi_{j(V)}$ has a unique preimage in the domain of $\phi_V$.
\end{lemma}
\begin{proof}
The homogeneous equations of the first image in degree $a$ form the kernel of $\operatorname{Sym}^a V\to H^0(Z,M^{ma})$. The corresponding multiplication for the second map is its composite with $j$, so the kernels agree. For the last assertion, choose an open of the domain on which $\phi_V$ is an isomorphism onto an open in the common image closure. The rest of the domain has smaller dimension, so the closure of its image can be removed. Pull the remaining open back by $\phi_{j(V)}$.
\end{proof}

For a closed point $x$ let $P_x=F(\kk(x))$. For a closed point $y$ put $Q_y=R(\kk(y))$. The formula for the right adjoint and perfectness imply the equivalences
\begin{equation}\label{eq:slices}
        y\in\Supp P_x
       \quad\Longleftrightarrow\quad (x,y)\in\Supp P
       \quad\Longleftrightarrow\quad x\in\Supp Q_y.
\end{equation}
Indeed each condition tests the same derived residue-field fiber, allowing a dual, a line twist and a shift.

\begin{lemma}\label{lem:ratios}
Let $(x,y)$ be a closed point of $\Supp P$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item If $t_m(s_0)(y)\ne0$ then $s_0(x)\ne0$ and for every $s\in H^0(X,\omega_X^m)$ one has
\[
                 \frac{s(x)}{s_0(x)}=\frac{t_m(s)(y)}{t_m(s_0)(y)} .
\]
\item If $r_m(u_0)(x)\ne0$ then $u_0(y)\ne0$ and for every $u\in H^0(Y,\omega_Y^{-m})$ one has
\[
                 \frac{u(y)}{u_0(y)}=\frac{r_m(u)(x)}{r_m(u_0)(x)} .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Trivialize both canonical lines at the points. On the nonzero derived fiber of $P$ at $(x,y)$, equation~\eqref{eq:pos} reads $s(x)B=t_m(s)(y)\id$, where $B$ is the fiber of $b^{(m)}$ in these frames. Taking $s=s_0$ makes $B$ an invertible scalar, proving (i). Equation~\eqref{eq:neg} gives $u(y)B=r_m(u)(x)\id$ and proves (ii).
\end{proof}

\begin{lemma}\label{lem:point}
A nonzero object $C$ of $\D(Z)$ with finite support, $\End(C)=\C$ and $\Hom(C,C[j])=0$ for $j<0$ is a shifted skyscraper sheaf.
\end{lemma}
\begin{proof}
Complexes with finite support split according to the points of that support, since sheaves at distinct points are orthogonal in all degrees. Simplicity leaves only one point. If the lowest and highest nonzero cohomology degrees are $a<b$, a residue-field quotient of $\HH^b(C)$ and a socle inclusion into $\HH^a(C)$ yield a nonzero map between these sheaves. The composite
\[
           C\longrightarrow\HH^b(C)[-b]\longrightarrow
             \HH^a(C)[-b]\longrightarrow C[a-b]
\]
is nonzero on $\HH^b$, a contradiction. Thus $C$ is a shifted finite-length module. Its maximal ideal acts by nilpotent scalars and therefore by zero. Its endomorphism algebra forces the resulting vector space to have dimension one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bir}]
Suppose first that $K_X$ is big. Choose $m$ such that $|mK_X|$ is birational onto its image, using the linear-system characterization of bigness \cite[Section~2.2]{Laz}. By Lemma~\ref{lem:systems} applied to $t_F$, we can choose a closed $y$ off the base locus of the transferred system such that its value comes from a unique point $x$ in the domain of $|mK_X|$. Choose $s_0$ with $t_m(s_0)(y)\ne0$. Proposition~\ref{prop:good} gives $F(Q_y)\simeq\kk(y)$. All points of $\Supp Q_y$ have the prescribed value under $|mK_X|$ by \eqref{eq:slices} and Lemma~\ref{lem:ratios}(i). Thus the support is $\{x\}$. Full faithfulness and Lemma~\ref{lem:point} give $Q_y\simeq\kk(x)[b_0]$ for some $b_0\in\mathbb Z$.

If $-K_Y$ is big, take $|-mK_Y|$ birational onto its image and apply Lemma~\ref{lem:systems} to $r_F$. A general closed $x$ has a transferred value arising from a unique $y$ in the domain of $|-mK_Y|$. Now Lemma~\ref{lem:ratios}(ii) puts $\Supp P_x$ at this one point. Again Lemma~\ref{lem:point} applies. In both cases there is a point $x$ for which $F(\kk(x))$ is a shifted skyscraper.

We recall the passage to the graph in order to specify the resulting correspondence \cite{Cal,LLZ,Voet}. By openness of fiberwise cohomological concentration for a perfect family and flatness in the unique degree \cite[Lemma~3.31 and the proof of Corollary~6.14]{Huy}, after a shift and shrinking around $x$ the kernel is a sheaf flat over an open $U$ of $X$. Its fibers have Hilbert polynomial one. The support is finite over $U$ by properness and quasi-finiteness, and the direct image of the sheaf is a line bundle $N$. The finite algebra of the scheme-theoretic support acts faithfully on $N$, so it embeds into $\mathcal End(N)=\OO_U$ as a unital $\OO_U$-algebra and equals $\OO_U$. Thus the support is the graph of a morphism $f\colon U\to Y$. Orthogonality of distinct point images makes $f$ injective on closed points. It is dominant by dimension and generically of degree one in characteristic zero. Shrinking gives the asserted isomorphism of opens.

For completeness, take a smooth projective resolution $W$ of the graph closure, with maps $u,v$ as in the introduction. By \eqref{eq:nonvan} for $m=1$, the map on the unique nonzero cohomology sheaf over the graph open is nonzero at its generic point. Pull back that cohomology sheaf from $B$ to $W$ by ordinary pullback and divide by torsion. The resulting rank-one sheaf inherits a generically nonzero map to its twist by $u^*\omega_X^{-1}\otimes v^*\omega_Y$. Taking double duals gives a nonzero section of this line bundle, as in the birational comparison of \cite[Theorem~4.2.3]{Voet}.

For compatible canonical divisors write
\[
            D=v^*K_Y-u^*K_X=K_{W/X}-K_{W/Y}.
\]
The distinction between linear equivalence and an inequality for these particular divisors matters here. The section gives $D+\operatorname{div}(h)\geq0$ for a rational function $h$. Pushing forward by $u$ yields $\operatorname{div}_X(h)\geq u_*K_{W/Y}\geq0$. Here $u_*K_{W/X}=0$ and $K_{W/Y}$ is effective. Thus $h$ has no poles in codimension one on the normal projective variety $X$, so it is constant and $D\geq0$. Since the relative canonical divisors of birational morphisms between smooth varieties have positive coefficients on precisely the exceptional primes, every $v$-exceptional prime is $u$-exceptional. The number of exceptional primes of $u$ is $\rho(W)-\rho(X)$, and likewise for $v$. Indeed they span the relative divisor space by subtracting the pullback of the pushforward, and are independent by the negativity lemma \cite[Lemma~3.39]{KM}. This proves $\rho(X)\leq\rho(Y)$.
\end{proof}

\begin{remark}[The transfers on the graph]\label{rem:graph}
In the birational case, the section of $\OO_W(D)$ in the proof is a scalar multiple of its canonical section $\delta_D$, since the rational function $h$ is constant. Normalize $b$ by that scalar so the section equals $\delta_D$. Then the two kernel identities become
\[
    v^*t_m(s)=\delta_D^m u^*s,\qquad
    u^*r_m(w)=\delta_D^m v^*w .
\]
Indeed these equalities hold on the graph open and both sides extend regularly on $W$. Thus the same effective divisor measures the change of both linear systems. In particular the first map identifies the two canonical rings by birational invariance, while the second can be a strict inclusion.
\end{remark}

\begin{example}\label{ex:pencil}
The two possible locations of the anticanonical bigness hypothesis differ even for surfaces. Let $\pi\colon Y\to X=\PP^2$ blow up the nine distinct base points of a general pencil of cubics. Pullback is fully faithful by $\RR\pi_*\OO_Y=\OO_X$. Here $-K_X$ is ample, whereas $-K_Y$ is the class of a fiber of the induced elliptic fibration and has Iitaka dimension one. Already in degree one the two anticanonical systems have vector space dimensions $2$ on $Y$ and $10$ on $X$. The target hypothesis in Theorem~\ref{thm:bir} does not follow from bigness on the source.
\end{example}

\Needspace{13\baselineskip}
\section{Equivalences and the Fano case}\label{sec:rigidity}

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
In case (i), $t_m$ is surjective by Theorem~\ref{thm:rings}. Global generation on $Y$ and Proposition~\ref{prop:good} put every skyscraper of $Y$ in the image. Skyscrapers form a spanning class and the image is admissible, so $F$ is an equivalence.

In case (ii), $r_m$ is surjective. For each closed point $x$ take $u$ such that $r_m(u)(x)\ne0$. Equation~\eqref{eq:neg}, restricted to $\{x\}\times Y$ and with the source line trivialized, gives a composite
\[
      P_x \xrightarrow{b^{(m)}_x} P_x\otimes\omega_Y^m
                  \xrightarrow{u_{P_x}}P_x
\]
equal to multiplication by a nonzero scalar. The first map is a split monomorphism, and the middle object is simple because $\End(P_x)=\C$. Thus $b_x^{(m)}$ is invertible. In its factorization into $m$ maps the first factor $b_x$ is again a split monomorphism with simple target, hence invertible. Derived Nakayama applied to the cone of $b$ now gives an isomorphism $FT_X\simeq T_YF$.

The admissible image $\cA$ is therefore preserved by the Serre functor of $Y$ in both directions. Serre duality makes the decomposition by $\cA$ and $\cA^\perp$ completely orthogonal. In such a decomposition the indecomposable object $\OO_Y$ lies in one summand, and all skyscrapers lie in the same summand by their nonzero maps from $\OO_Y$. The other summand vanishes by spanning. Since $\cA\ne0$, it is all of $\D(Y)$.

For an endofunctor the dimensions of the two section spaces coincide in every degree. A nonzero full exact functor is faithful by \cite[Theorem~1.2]{COS}. Semiampleness of either sign supplies the required degree.
\end{proof}

\begin{corollary}\label{cor:min}
If $X$ is of general type and $K_Y$ is semiample, then every $F$ as above is an equivalence. In particular, between two varieties of general type it suffices that the target be minimal.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:bir} gives birationality, so all plurigenera agree by birational invariance. Apply Theorem~\ref{thm:rigidity}(i). For a nef and big canonical divisor semiampleness follows from the basepoint-free theorem \cite[Theorem~3.3]{KM}.
\end{proof}

\begin{corollary}\label{cor:fano}
Let $X,Y$ be smooth Fano varieties of the same dimension $d\geq 2$. If $F\colon\D(X)\to\D(Y)$ is fully faithful, then
\begin{equation}\label{eq:bound}
          (-K_X)^d-(-K_Y)^d
          \ \geq\ (d-1)\big(\rho(Y)-\rho(X)\big)\ \geq\ 0 .
\end{equation}
If the Picard numbers or the anticanonical degrees agree, $F$ is of the form $f_*(-\otimes N)[a]$ for an isomorphism $f\colon X\to Y$, a line bundle $N$ and a shift $a$.
\end{corollary}
\begin{proof}
Use the common resolution from Theorem~\ref{thm:bir} and put $A=u^*(-K_X)$, $B'=v^*(-K_Y)$. Both are nef, and $A-B'=D\geq0$. Expand
\[
       A^d-(B')^d=\sum_{j=0}^{d-1} D\cdot A^j(B')^{d-1-j}.
\]
All prime contributions are nonnegative. There are precisely $\rho(Y)-\rho(X)$ primes $G$ exceptional for $u$ but not for $v$. Fix such a $G$ and let $c=\operatorname{codim}_X u(G)\geq2$. Its coefficient in $D$ is at least $c-1$. Indeed at a general smooth point of the center, $c$ transverse parameters pull back to functions divisible by a local equation of $G$. In the wedge of their differentials at most one factor can contribute the differential of this equation, leaving at least $c-1$ factors of the equation.

For $0\le j\le d-c$ the intersection $G\cdot A^j(B')^{d-1-j}$ is a positive integer. To see positivity, cut $G$ by the pullbacks of $j$ general members of a very ample multiple of $-K_X$. The cuts meet the open of $G$ on which $v$ is an isomorphism onto its image, since its image under $u$ contains a dense open in the $(d-c)$-dimensional center. More explicitly, the complement of that dense open in the center has dimension less than $d-c$. General hyperplanes cut the center properly and cannot place the entire intersection in that complement, even for $j=d-c$. They therefore give an effective cycle with nonzero pushforward under $v$. Intersecting there with the remaining powers of $-K_Y$ gives positivity, and integrality holds for the original Cartier divisors. The contribution of $G$ is at least $(c-1)(d-c+1)\geq d-1$. Summing proves \eqref{eq:bound}.

Equality of degrees implies equality of Picard numbers. In the latter case the two exceptional sets coincide in codimension one, so the map is an isomorphism in codimension one. All anticanonical section spaces agree by extension across codimension two. Theorem~\ref{thm:rigidity}(ii) gives equivalence, and the final assertion follows by Bondal--Orlov reconstruction \cite{BO}.
\end{proof}

\begin{example}
For the blow-up $Y\to\PP^2$ at a point, derived pullback gives a proper embedding. The degree drops from $9$ to $8$ and the Picard number rises from $1$ to $2$, giving equality in the first inequality of \eqref{eq:bound}.
\end{example}

\Needspace{12\baselineskip}
\section{A canonically polarized source without a birational morphism}\label{sec:example}

A proposed strengthening of birationality asks for a proper birational morphism from the target to the source whenever $K_X$ or $-K_X$ is ample \cite[Conjecture~5.1.5]{Voet}. We treat the positive sign. A standard flip gives the desired small birational map. Passing to a double cover makes the source canonically polarized while preserving the normal bundles at the flipping loci.

\begin{proposition}\label{prop:flip}
There exist smooth connected projective fourfolds $X,Y$ with $K_X$ ample and a fully faithful functor $\D(X)\hookrightarrow\D(Y)$ such that no birational morphism $Y\to X$ exists.
\end{proposition}
\begin{proof}
Let $C\subset\PP^6$ be the projective cone over the Segre embedding of $\PP^1\times\PP^2$, with vertex $o$. Its two incidence resolutions are
\[
 X_0=\PP_{\PP^1}\big(\OO\oplus\OO(-1)^{\oplus3}\big),
 \qquad
 Y_0=\PP_{\PP^2}\big(\OO\oplus\OO(-1)^{\oplus2}\big).
\]
Indeed write a point of $C$ as $[z:M]$, with $M$ a $2\times3$ matrix of rank at most one. The two resolutions record respectively a line containing the columns and a line containing the rows of $M$. Both maps are isomorphisms away from $o$. Write $H$ for the pullback of the hyperplane class of $C$, equal to the relative $\OO(1)$ on each bundle, and $h_i$ for the pullback from $\PP^i$ of its hyperplane class. The exceptional sections are $\PP^1$ and $\PP^2$, with respective normal bundles $\OO(-1)^{\oplus3}$ and $\OO(-1)^{\oplus2}$. Recording both lines gives the common blow-up
\[
              W_0=\PP_{\PP^1\times\PP^2}
                         \big(\OO\oplus\OO(-1,-1)\big).
\]
For example, near the exceptional section of $X_0$ this records the direction in the three normal coordinates, which is the blow-up of the zero section. The other description follows by interchanging the factors.

Fix $a\geq5$. Let $C'\to C$ be the finite flat double cover defined by a general section of $\OO_C(2a)$ nonvanishing at $o$, with square root line $\OO_C(a)$. Denote the base changes of $X_0,Y_0,W_0$ by $X,Y,W$, and the two covering maps by $\pi_X,\pi_Y$. On each resolution the branch divisor is smooth by Bertini and disjoint from the exceptional section. It is nonempty and reduced, so the defining section is not a rational square in a rational frame. Thus the covers are smooth and connected. Since blow-up commutes with flat base change, $p'\colon W\to X$ blows up two disjoint copies of $\PP^1$, and $q'\colon W\to Y$ blows up two disjoint copies of $\PP^2$. On each common exceptional divisor $E_i\simeq\PP^2\times\PP^1$ the maps to $Y$ and $X$ use the first and second projections, and $\OO_{E_i}(E_i)=\OO(-1,-1)$.

The projective bundle formula gives $K_{X_0}=-4H+h_1$ and $K_{Y_0}=-3H-h_2$. The double cover formula yields
\[
             K_X=\pi_X^*((a-4)H+h_1),\qquad
             K_Y=\pi_Y^*((a-3)H-h_2).
\]
The incidence embedding $X_0\hookrightarrow C\times\PP^1$ makes $H+h_1$ very ample, so $K_X$ is ample. On a line of either exceptional plane in $Y$ the canonical divisor has degree $-1$. In particular the varieties are not isomorphic. Both blow-ups increase the Picard number by two, so $\rho(X)=\rho(Y)$. Any birational morphism $Y\to X$ would then contract no curve, as the pullbacks of numerical divisor classes would span $N^1(Y)_{\mathbb R}$. It would be finite and hence an isomorphism.

It remains to verify the embedding. This is the standard flip functor of Bondal and Orlov \cite[Theorem~3.6]{BOflip}, also described in \cite[Theorem~1]{BFR}. We give the argument for the two disjoint centers. In this paragraph suppress all derived symbols. For $A\in\D(X)$ put $F(A)=q'_*p'^*A$ and complete the adjunction counit to a triangle
\[
                 q'^*F(A)\longrightarrow p'^*A\longrightarrow C_A
                                \longrightarrow q'^*F(A)[1].
\]
By Orlov's blow-up formula \cite{OrBl}, $C_A\in\ker q'_*$ lies in the subcategory generated, for each inclusion $j_i\colon E_i\hookrightarrow W$, by
\[
        j_{i*}\OO(-2,-1),\qquad j_{i*}\OO(-1,-1),\qquad j_{i*}\OO(0,-1)
\]
in this semiorthogonal order. Indeed the exceptional block is the pullback of $\D(\PP^2)$ tensored by the relative $\OO(-1)$, which is $\OO(-1,-1)$ on $E_i$. Taking the collection $\OO(-1),\OO,\OO(1)$ on $\PP^2$ gives the three objects displayed above. The two blocks are mutually orthogonal. For $k=-2,-1$, all graded Homs from $C_A$ to $j_{i*}\OO(k,-1)$ vanish. They vanish for $q'^*F(A)$ by adjunction and for $p'^*A$ since its restriction comes from $\PP^1$ and $H^\bullet(\PP^2,\OO(k))=0$. Thus $C_A$ belongs to the subcategory generated by the two objects $j_{i*}\OO(0,-1)$. For any $B_0\in\D(X)$ we have
\[
        j_i^!p'^*B_0=j_i^*p'^*B_0\otimes\OO(-1,-1)[-1].
\]
Hence all graded Homs from these last two objects to $p'^*B_0$ vanish by $H^\bullet(\PP^2,\OO(-1))=0$. Applying $\Hom(-,p'^*B_0[j])$ to the triangle for each $j$ and using adjunction identifies the map induced by $F$ on all graded Homs with an isomorphism. This proves full faithfulness.
\end{proof}

On this common resolution the difference $q'^*K_Y-p'^*K_X$ equals $E_1+E_2$. Although effective, it has degree $-1$ on a line in a fiber of $q'$ contained in either $E_i$. In particular, the canonical section of $\OO_W(E_1+E_2)$ restricts to zero on such a line. Restricting the inclusion $p'^*\omega_X\hookrightarrow q'^*\omega_Y$ to the line therefore gives the zero map. This explains why the canonical inequality alone cannot force the map $Y\dashrightarrow X$ to be regular.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{Declaration of generative AI use}
The author used generative AI tools, including OpenAI's ChatGPT (Codex), for literature searches, comparisons with related work, development and refinement of proof strategies and examples, and revision of the exposition and \LaTeX{} source. The author assumes responsibility for the mathematical arguments, references and final text.

\end{document}